\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Fixed-parameter bounds for hazard-free Boolean circuits},
 pdfauthor={William Bergamo},
 pdfsubject={Eliminating hazards under a bound on the number of unstable inputs},
 pdfkeywords={circuit complexity, hazard-free computation, fixed-parameter tractability, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\st}{\mathord{*}}
\newcommand{\cost}{2^{O(k)}(n+1)^{O(1)}}

\newcommand{\parity}{\operatorname{par}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 002 \quad / \quad RESEARCH DRAFT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Fixed-parameter bounds for\\[3pt] hazard-free Boolean circuits\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 15 December 2026 \quad / \quad Revised 23 December 2026\par}
\end{center}
\begin{abstract}
A circuit can give an unknown answer even when every completion of
its input gives the same bit. We construct one circuit that avoids
this hazard for every placement of at most $k$ unknown bits. For a
source of size $s$ on $n$ inputs, the size is $\cost(s+1)$ and the
deterministic construction time is $2^{O(k)}(n+s+1)^{O(1)}$. Both
bounds are polynomial for $k=O(\log n)$ and polynomial $s$.
Parity repairs a disagreement caused by filling an unknown bit.
When a repair requires a fresh start, many branches can use the
same subcircuit. We bound the number of such subcircuits by recording
permissions for unknown bits in blocks with few stars.
Lean verifies both size bounds and the deterministic construction
time, including input and output on a finite controller with eight
binary stacks.
\end{abstract}

\section{The question and the bounds}
Put an unknown bit $\st$ on the first input of
\[
 C(x_1,x_2)=(x_1\vee\neg x_1)\wedge x_2.
\]
At $(\st,1)$ the OR gate sees two unknowns and the circuit outputs
$\st$. Yet $C(0,1)=C(1,1)=1$. This is a \emph{hazard}. Here we can
just keep the wire $x_2$. How can we repair an arbitrary circuit
when we do not even know which inputs will be unknown?

A partial word in $\{0,1,\st\}^n$ has a \emph{star} at each unstable
position. Its completions replace stars independently by bits.
AND and OR take minimum and maximum in $0<\st<1$. Negation
exchanges 0 and 1 and fixes $\st$. Induction on the gates shows
that every stable result agrees with every completion. A circuit
is \emph{$k$-hazard-free} if its output equals the forced bit whenever all
completions of a word with at most $k$ stars agree. We allow binary AND and OR, unary NOT, constants
and unrestricted reuse. Size counts distinct nodes including inputs.
All logarithms are binary unless marked otherwise.

\begin{theorem}\label{main}
Given a circuit of size $s$ on $n\ge1$ inputs and $1\le k\le n$, one
can construct an equivalent $k$-hazard-free circuit of size at most
$\cost(s+1)$ in deterministic time $2^{O(k)}(n+s+1)^{O(1)}$.
\end{theorem}

For $k=0$ the original circuit suffices. For $k>n$ use $k=n$.
The circuit receives only the partial input. Even at
$k=\lceil\log n\rceil$, when listing the $\binom nk$ possible sets
of exactly $k$ positions takes superpolynomial time,
the factor $2^{O(k)}$ is polynomial in $n$.

\newpage
\linespread{1.10}\selectfont
\noindent\field{A misleading disagreement}
Give Alice a word forcing 1 and Bob a word forcing 0. They must have opposite \emph{known} bits somewhere. Otherwise
they would have a common completion. In the example, try filling
Alice's star with 0.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & Word & Forced output & Completion & Parity of completion\\
\midrule
Alice & $(\st,1)$ & 1 & $(0,1)$ & odd \\
Bob   & $(1,0)$   & 0 & $(1,0)$ & odd \\
\bottomrule
\end{tabular}
\end{center}
On the completions, $\neg x_1$ separates Alice from Bob. On the
original words it gives Alice a star. The equal parities tell us
where to look instead. Deleting the differing first bits leaves
opposite parities on the remaining bits. Here the remaining bit
is $x_2$, which separates the original words.

\medskip
\noindent\field{From two bits to a circuit}
The same calculation works in any group of positions in which only
Alice can have a star and she has just one. Bob gives the parity of
the group. Alice fills her star to match it. If that bit causes the
disagreement, the parity on the remaining positions
distinguishes the two words. Once the parity report, the position
and the sign of the disagreement are fixed, the same test works
for every pair in the branch. There is no need to identify a second particular
bit. Alice and Bob describe a proof about sets of inputs. Their
choices become OR and AND gates. The circuit never tests for a star.

\medskip
\noindent\field{Why starting over is affordable}
If the offending position has no such group yet, give it one and
decrease the number of stars still allowed outside the groups.
Restart the argument for \emph{all} words meeting the new conditions.
The next circuit can forget the old parities, the tentative
completions and the path to this point. It can therefore feed every
branch that reaches these conditions.

We call these conditions a \emph{state}. Its description says which
side may have stars at each position and gives two remaining
allowances. To compress the description, we use $O(1+k/b)$ blocks
and choose one of $2^{O(b)}$ colorings per block. A color records permission at a position.
Here $b$ is of order $1+\log\log(2n)$. Multiplying these choices gives $2^{O(k+b)}$.
The extra factor $2^{O(b)}$ fits in a polynomial in $n$.
The key is to change one star's permission while preserving it
at every other star. At positions known on both sides, the colors
are free to change.

\medskip
\noindent\field{How this compares}
Ikenmeyer et al.\ give a size bound
$(\mathrm e n/k)^{2k}(|C|+7)$ and ask whether the polynomial
exponent can be independent of $k$~\cite[Corollary 1.10 and Section 7]{IK}.
Ren's Theorem~1~\cite{Ren} and Theorem~\ref{main} here both give
such a bound. Ren obtains $2^{O(k\log(k+2))}$ as the parameter
factor for size and construction time. His Section~6 asks about
$2^{O(k)}$, the factor here. Section~\ref{scope} compares the two
constructions. We make no corresponding depth claim.

\medskip
\noindent\field{Reading the proof}
Sections~\ref{separate}--\ref{repair} turn the example into
circuit rules. Section~\ref{simple} gives an elementary construction.
For the sharper bound, Section~\ref{count} counts the states using
the two lemmas proved in Sections~\ref{fast} and~\ref{change}.

\newpage
\linespread{1.15}\selectfont
\section{Separating two sets of partial inputs}\label{separate}

Let $f$ be the function computed by the original circuit. Alice has
a word in $X$, the set of words with at most $k$ stars on which every
completion gives 1. Bob has a word in $Y$, defined in the same way
with answer 0. We seek a circuit returning a stable 1 on $X$ and a
stable 0 on $Y$. These requirements include the complete inputs.
On a word with disagreeing completions the output must already be
$\st$ by soundness.

This separation viewpoint is related to the restricted hazard-free
Karchmer--Wigderson game \cite[Proposition 32]{IKS}. We spell out
the circuit rules since sharing is crucial here. A subproblem is
an ordered pair $(P,Q)$ of subsets of $X,Y$. A circuit separating
larger sets can be reused for smaller sets. Keeping both sets
separately also handles an empty side. For $P=\varnothing$ a
constant 0 works, and for $Q=\varnothing$ a constant 1 works.

\medskip
\noindent\field{Private announcements}
If Alice partitions $P$ by a function of her own word, take the
OR of the circuits for the parts against the same $Q$. For Bob use
AND and keep $P$ fixed. The gates do not compute the message.
For each Alice word some child is stably 1, while for each Bob
word all children are stably 0. The dual reasoning proves the
AND rule. Announcements depend only on the speaker's word and the
public choices made so far. If several choices are legal we can
fix the first one in a public order. A transcript is the resulting
sequence of choices. The words consistent with it are still described
by one set for Alice and one for Bob.

\medskip
\noindent\field{Using the original circuit}
Push negations to signed literals, keeping both polarities of
every node. The new size $s'$ is at most $2s$ in the convention
where signed literals are terminals. Fix a transcript of messages.
Each party now chooses a completion of its own word by a prescribed
rule. Write $c_A(x)$ and $c_B(y)$ for these completions. For each
node $g$ of the ordinary circuit we want to separate
\[
 P_g=\{x\in P:g(c_A(x))=1\},\qquad
 Q_g=\{y\in Q:g(c_B(y))=0\}.
\]
An OR gate takes the union on Alice's side and the intersection on
Bob's. An AND gate does the reverse. Thus the original gates work
unchanged as soon as we have a separator for each signed literal.
Constants cause no difficulty. At the output, $P_g=P$ and $Q_g=Q$.

\medskip
\noindent\field{What is left at a literal}
The sign of a literal fixes a position $i$ and a bit $a$.
For $x\in P_g$ and $y\in Q_g$, the completed bits there are
$a$ and $1-a$, respectively. For instance, $a=0$ for $\neg x_i$. When both
bits were stable, the original literal suffices. The obstruction
is that the difference may have arisen by filling a star.
The next section gives a repair that preserves sharing. In
particular, the separator built for one literal works for all
ordinary gates using it in the same transcript.

\medskip
\noindent\field{Why we keep sets of words}
For the example in Section~1, after the tentative completion,
Alice's word belongs to $P_{\neg x_1}$ and Bob's to $Q_{\neg x_1}$.
A single witness of disagreement for this pair would say nothing
about another pair reaching that literal. The replacement circuit
must work on all of $P_{\neg x_1}$ and $Q_{\neg x_1}$. In the next
step we split these sets using private announcements, so that one
parity test will suffice on a whole branch.

\newpage
\section{Parity repair and restarts}\label{repair}

A state has a family of sets of positions called \emph{masks}.
Each mask has an owner, Alice or Bob. Only the owner may have
a star in the mask, and the owner may have at most one. A position
in no mask is \emph{uncovered}. Two counters $u,v$ bound the
numbers of uncovered stars of Alice and Bob, respectively.
Initially the family is empty and $u=v=k$. Each condition on
stars concerns just one side of the separating problem.

\medskip
\noindent\field{Matching parity}
For each covered position $i$ fix a containing mask $M_i$ publicly.
In every mask the nonowner announces the parity of its bits.
An uncovered star is filled with 0. A covered star at $i$ is filled by
\begin{equation}\label{fill}
 p_i\ \oplus\ \parity(M_i\setminus\{i\}),
\end{equation}
where $\oplus$ is addition modulo two, $p_i$ is the nonowner's
parity on $M_i$ and the remaining parity is taken on the owner's
word. In the first example, with $M_1=\{1,2\}$, Alice inserts
$1\oplus 1=0$. This is a private completion
once the announcements are fixed. Even for overlapping masks the
rule only uses stable bits and asks for agreement on the selected
mask at the star being filled.

Apply Section~\ref{separate}. At a literal with completed bits
$a,1-a$, split privately on whether the bit was a star. The two
sides cannot both have a star there. Within a mask one side is
stable, and uncovered stars were all filled with 0. If an
announcement is impossible on one side, use the constant required
on the other side. If both bits are stable, use the literal itself. Otherwise
exactly one party has a star.

\medskip
\noindent\field{Covered star}
Both parties have total completed parity $p_i$ in $M_i$, since
the owner has its unique star at $i$. On deleting $i$ the
respective parities are $p_i\oplus a$ and $p_i\oplus(1-a)$.
All remaining bits in the mask are stable. Test whether their
parity equals $p_i\oplus a$. The test returns 1 for every Alice
word in the branch and 0 for every Bob word, regardless of which
party owns the mask.
It also works for an empty remainder, whose parity is 0.
To see the gate cost, let $E,O$ indicate even and odd parity of
the prefix already read, starting at $(1,0)$. For the next bit $z$
replace them simultaneously by
\[
 ((E\wedge\neg z)\vee(O\wedge z),\quad
  (O\wedge\neg z)\vee(E\wedge z)).
\]
Each polarity uses two ANDs and one OR, for at most $10n+2$
nodes in all with signed literals.

\medskip
\noindent\field{Uncovered star}
Only the side with completed bit 0 can have a star. If that
side's bound is zero, it has an empty domain in this branch.
Otherwise protect $i$ by a mask owned by that side and decrease
only its counter. The new masks must respect the ownership and
one-star conditions, and all previously covered stars must remain
covered. Then the new state contains both sets of words in this
branch. Reuse its separator, forgetting the earlier parity reports.
The sum $u+v$ decreases, so these dependencies are acyclic.

\newpage
\medskip
\noindent\field{What a restart must preserve}
For a state $D$, let $X_D$ be \emph{all} words in $X$ satisfying
Alice's conditions and $Y_D$ all words in $Y$ satisfying Bob's.
Any initial partition conditions stay in force. Suppose a branch
reaches a new state $D'$ with remaining obligations $P',Q'$.
It suffices to prove
\[
                  P'\subseteq X_{D'},\qquad Q'\subseteq Y_{D'}.
\]
There is no reverse inclusion to prove. A separator for
$(X_{D'},Y_{D'})$ already gives the right stable answer on each
of these subsets. In particular it need not reproduce the value of
the old literal on unrelated words. This is why the construction
may restart at the \emph{output} of the original circuit.

\medskip
\noindent\field{Two branches, one wire}
Consider the function $x_4$ computed by
\[
 (x_1\vee\neg x_1)\wedge(x_3\vee\neg x_3)\wedge x_4
\]
with $k=2$. Suppose Alice owns the mask $\{1,2\}$, the remaining
positions are uncovered and $(u,v)=(1,2)$. Take Alice's word
$(\st,0,\st,1)$. Two possible words for Bob give different reports
on the mask.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ccc@{}}
\toprule
Bob's word & Bob's parity on $\{1,2\}$ & Alice's completion \\
\midrule
$(0,0,1,0)$ & 0 & $(0,0,0,1)$\\
$(1,0,1,0)$ & 1 & $(1,0,0,1)$\\
\bottomrule
\end{tabular}
\end{center}
In both branches the completed literal $\neg x_3$ gives 1 for
Alice and 0 for Bob. In both it reads a star on Alice's actual word.
For these inputs the parties can choose the same new mask
$\{3,4\}$ owned by Alice. For example, in the construction of
Section~\ref{simple}, name the positions $000,001,010,011$. Each party can require the middle bit to be 1.
This isolates position 3 from every other star.

The successor keeps the two masks, their owner and $(u,v)=(0,2)$.
It accepts either old parity. A single wire from its output supplies
the repair in both branches. The old reports still determine the
wiring in the two parent branches, but they cost no extra copies
of the successor. This is a static circuit with shared gates.
No execution goes back to an earlier gate.

Section~\ref{simple} implements protection with overlapping masks,
giving Theorem~\ref{lean}. Sections~\ref{fast}--\ref{count} use a
short description of a partition to prove Theorem~\ref{main}.
Recording $k$ individual positions can require $\log\binom{n}{k}$
bits. We will index the states using only $O(k+\log(2n))$ bits.

\newpage
\section{An elementary fixed-parameter bound}\label{simple}

\begin{theorem}\label{lean}
For all $n,k\ge0$, there is an equivalent $k$-hazard-free circuit
of size at most $C(k)(s+1)(n+1)^2$ with signed literals counted
as terminals, where $C(k)=2^{O((k+1)^2\log(k+2))}$.
\end{theorem}
\begin{proof}
Write $\ell=1+\lfloor\log(n+1)\rfloor$ and $r=(2\ell+1)^k$.
Assign distinct $\ell$-bit names to the positions. Make a list of
$r$ sets by imposing $k$ conditions on a name, each a prescribed
value of one bit or a vacuous condition. Given $i$ and up to $k$
stars on one side, a set in the list contains $i$ and no star
other than possibly $i$. For each other star choose a bit
distinguishing it from $i$ and require the bit of $i$.

On an uncovered star at $i$, have each side announce such a set
against its own stars. Add their intersection as the new mask.
It contains $i$ and no other star on either side. The other party
was stable there. Old masks remain valid. The successor state
depends only on the current state, the owner and the two list
indices. In particular it need not store $i$. At most $2k$ masks
are ever used.

For an explicit count, if each of $r$ possible messages requires
at most $z$ new nodes, combining the choices costs at most
$r(z+1)+1$ nodes, allowing a default constant. Two successive
messages therefore cost at most $E(r,z)=r(r(z+1)+2)+1$. Set
\[
 W=10n+4+E(r,0),\qquad H=E(2^{2k},s'W).
\]
Build the at most $2r^2$ possible successors once each. If the
chosen counter is zero, use a constant in that slot. Relative
to this library an uncovered literal uses one split between the
ordinary literal and the two announcements, and a covered literal
uses one split between the literal and the parity test. Only the
possible star owner needs to split. Both costs are at most $W$.
A whole copy costs at most $s'W$. Each side can send at most
$2k$ parity bits, so the additional cost per state is at most $H$.

With $t=u+v$ the total cost is at most $(2r^2+1)^{t+1}(H+1)$.
Indeed for $t=0$ the library needs at most $2r^2$ constants.
For $t>0$ the bound follows by paying for $2r^2$ copies of the
preceding bound and adding $H$. Now $2r^2+1\le 3r^2$,
$E(r,z)+1\le(r+2)^2(z+1)$ and $W+1\le19(n+1)r^2$.
At $t=2k$ the total is thus at most
\[
 3^{2k+1}(2^{2k}+2)^2\,19(s'+1)(n+1)\,r^{4k+4}.
\]
Put $q=k(4k+4)$. Then $r^{4k+4}\le3^q\ell^q$ and
$\ell^q\le q!\binom{\ell+q}{q}\le q!\,2^{1+q}(n+1)$.
Using $s'\le2s$ gives the claim, with
$C(k)=38\cdot3^{2k+1+q}(2^{2k}+2)^2 q!\,2^{1+q}$.
\end{proof}

\newpage
\section{A smaller family of states}\label{fast}

To prove Theorem~\ref{main} we replace the list of overlapping masks
by a coloring. Write $I,J$ for the sets of stars of Alice and Bob.
The first step partitions the positions so that each block
contains few stars of each side.

A block may still contain many known bits. The bound we need is on
the number of stars it contains, so the parties can later describe
what happens at those stars without naming all the positions.

\begin{lemma}\label{hash}
For $1\le w\le n$ one can list a family of maps $[n]\to[w]$
such that every set of size at most $w$ is mapped injectively by
some member. The family has $2^{O(w)}(w\log(2n))^{O(1)}$ compact
descriptions, generated in the same time bound.
\end{lemma}
\begin{proof}
Write $L=\lceil\log(2n)\rceil$. We first reduce the range by
polynomial evaluation, then by a linear map, and finally by
recursively splitting the reduced range. For $w=1$ the constant map works.
Otherwise use the $L$ bits of each position name as the coefficients
of a polynomial of degree less than $L$. Work over a field of size
a power of two in $(w^2L,2w^2L]$. Among all evaluation points one
separates the chosen names, since fewer than $\binom{w}{2}L$ values
are forbidden by collisions. Fields of size $Q$ used here can be
constructed in time polynomial in $Q$ by trial division to find
an irreducible binary polynomial of degree $\log Q$.

Compress this image of size $m\le 2w^2L$ further. Send the binary
names to $b'=\lceil\log(2w^2)\rceil$ bits by listing all binary
Toeplitz matrices of the appropriate dimensions, constant on each
diagonal. With $a=\lceil\log m\rceil$ input bits there are
$2^{a+b'-1}$ choices, polynomial in $m,w$. For each nonzero
difference vector, its image
under a uniformly chosen matrix is uniform. Indeed, the first nonzero
column in the sum gives one fresh diagonal per output row, in order
from top to bottom. A union bound over pairs again gives an injective
choice on the desired set.

Split the ordered image of fewer than $4w^2$ values at every possible
cut. Some cut separates any $w$ distinguished images into parts of
sizes $\lfloor w/2\rfloor$ and $\lceil w/2\rceil$. Recurse separately
on both sides using Toeplitz compression and cuts, with disjoint output
ranges. Skip cuts with insufficient capacity. Smaller target sets can
be padded to size $w$ initially. At each recursive node requiring $v$
images the domain has size $O(v^2)$, so there are $(2v)^{O(1)}$
local choices. The sum of $\log(2v)$ over the tree is $O(w)$, by
summing $O(2^j\log(2+w/2^j))$ over its levels. This proves the
description and generation bounds.
\end{proof}

\noindent\field{Initial partition}
Set $b=\max(2,\lceil\log(2L)\rceil)$. The parties announce maps
$h_A,h_B$ from Lemma~\ref{hash} for $w=k$, injective on $I,J$
respectively. Group $h_A$ colors in batches of at most $b$.
Bob announces the counts of his stars in these $\lceil k/b\rceil$
sets. For each count $v>b$ he announces a fresh map as in the
lemma for those $v$ stars and subdivides by batches of $b$ colors.
This gives at most $\lceil k/b\rceil+k/b$ blocks, each having at
most $b$ stars per side. Indeed each split adds
$\lceil v/b\rceil-1\le v/b$ blocks, and subdividing cannot
increase Alice's count. The maps $h_A,h_B$
are retained for forming masks later. Section~\ref{count} counts
all choices.

\newpage
\section{Changing one star's color}\label{change}

Use colors $A,B,U$ for positions where only Alice can have a star,
only Bob can have one, or either can. The coloring describes
permissions, so it may change arbitrarily on positions with no stars.
It suffices to separate positions requesting \emph{different} colors.
In particular, two stars that keep the same color can also
share a field value in the construction below.

\begin{lemma}\label{colors}
For each block there is a public list of $2^{O(b)}$ colorings,
including the constant $U$ coloring. Suppose $i$ has color $U$
and exactly one party has a star there. Using $b^{O(1)}$ bits of
private announcements one can select a new listed coloring giving
$i$ its owner's color and preserving all other stars' colors. The
list and the announcement tree are constructible in polynomial
time in $n$.
\end{lemma}
\begin{proof}
Let $K$ be a field of size a power of two in $(16b^5,32b^5]$,
and $r=\lceil b/\log(b+1)\rceil$. Encode each position $i$ by a
polynomial $p_i$ in $r$ variables over $K$ of individual degree
at most $b$. Use its $L$ name bits as coefficients on distinct
monomials. This is possible since $(b+1)^r\ge2^b\ge L$. The total
degree is at most $b^2$. Distinct names give polynomials that differ
at some point of $K^r$, by repeated use of the univariate root bound.

Use colorings $i\mapsto\theta(p_i(P))$ with $P\in K^r$ and a
family of maps $\theta:K\to\{A,B,U\}$ realizing every prescription
on at most $2b$ field elements. There are $|K|^r=2^{O(b)}$
points. To obtain the family, greedily cover the at most
$(1+3|K|)^{2b}$ prescriptions. A random map covers any fixed one
with probability at least $3^{-2b}$, so some map covers that
fraction of the remaining list at each round. After $t$ rounds
at most $(1+3|K|)^{2b}\exp(-t/3^{2b})$ remain. This is less
than one for some $t=2^{O(b)}$. Include the constant $U$ map. Exhaustive search for
each greedy choice takes $2^{b^{O(1)}}$ time.

The remaining task is to select a coloring without announcing
the star positions. Let $P_0$ be the old evaluation point. Each party lists its stars
in a private order and announces their count. The owner marks its
slot for $i$. For every other slot, at position $j$, the speaker
gives a point separating $p_i$ and $p_j$. Include $P_0$ and interpolate a curve $\gamma:K\to K^r$
through the resulting at most $2b$ points at distinct fixed parameters.
Each coordinate has degree at most $2b$. Each speaker sends the
polynomials $p_j\circ\gamma$ for its slots, of degree at most $2b^3$,
and the desired colors, using $b^{O(1)}$ bits.

Slots requesting different colors have different polynomials. For
two unmarked slots use $P_0$ and their old colors. For the marked
slot use the separating witness. Repeated positions across parties
therefore cause no conflict. At most $\binom{2b}{2}2b^3<|K|$
parameters can give a conflicting collision. Choose the first good
parameter and the first suitable $\theta$. These choices depend only
on the transcript. For the message count, each point costs
$O(b)$ bits and each univariate polynomial costs
$O(b^3\log |K|)$ bits. The entire binary announcement tree has
at most $2^{b^{O(1)}}$ nodes. Finally $2^{b^{O(1)}}=n^{O(1)}$ for $n\ge2$,
as $b=O(1+\log\log(2n))$. The case $n=1$ has constant cost.
\end{proof}

\newpage
\section{Assembly and cost}\label{count}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix a transcript of the initial partition. Keep it throughout.
A state consists of one listed coloring per block and counters
$0\le u,v\le k$. Write $A,B,U$ also for the three color classes
over all blocks. Beyond the initial partition conditions the
requirements on the two words are exactly
\[
  I\cap B=\varnothing,\quad |I\cap U|\le u,\qquad
  J\cap A=\varnothing,\quad |J\cap U|\le v.
\]
Use the all-$U$ state with $u=v=k$ at the start. Partition $A$
into masks by $h_A$, owned by Alice. Do the same for $B$ using
$h_B$ and Bob. Injectivity gives the one-star condition in
Section~\ref{repair} and there are at most $k$ masks per owner.

After the parity reports and the ordinary circuit, a covered
star is handled by the parity test. For a star in $U$ use
Lemma~\ref{colors} in its block to give the position the owner's
color. Decrease that owner's counter. Every other star retains
its color. Thus both ownership conditions hold and the appropriate
uncovered count drops by one. This proves the required containment
of each side in the successor. Old parity reports are discarded.

\medskip
\noindent\field{Initial choices}
The two initial hash indices cost $\cost$ possibilities. For
$m=\lceil k/b\rceil$ the count vector has at most $\binom{k+m}{m}$
choices. Indeed a slack coordinate makes the
sum of the counts exactly $k$, and $\binom{k+m}{m}\le 2^{k+m}$.
There are at most $k/b$ heavy parts, with counts $v_j$
summing to at most $k$. By Lemma~\ref{hash} their additional map
indices together have at most
\[
  \prod_{j:\,v_j>b} 2^{O(v_j)}(v_j L)^{O(1)}
       \le 2^{O(k)} L^{O(k/b)}=2^{O(k)}
\]
possibilities. Here $\prod_j v_j^{O(1)}\le 2^{O(\sum_j v_j)}$
and $(k/b)\log L\le k$. Compact descriptions can be
expanded on all $n$ positions once the transcript is fixed.

\medskip
\noindent\field{Counting the distinct states}
Let $m'$ be the number of blocks and let $D$ bound the number of
listed colorings of one block. The two counters and the coloring
indices completely specify the state once the initial transcript
is fixed. Hence
\[
 \begin{aligned}
 \text{Number of states}
  &\le (k+1)^2D^{m'}
   \le (k+1)^2\bigl(2^{O(b)}\bigr)^{O(1+k/b)}\\
  &=(k+1)^2 2^{O(b+k)}\le \cost .
 \end{aligned}
\]
Here $2^b=O(L)$, and $(k+1)^2$ is absorbed by $2^{O(k)}$.
A whole block changes its coloring at a restart. Only the colors
at the other stars need to be preserved. Even if several choices
of the offending position lead to the same successor, its index
omits the position itself.

\newpage
\noindent\field{Cost of one state}
Build states in increasing order of $u+v$. For any earlier state
we have already paid for its entire circuit. Using it in a new
branch costs only a reference to its output. The new nodes are
accounted for as follows.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Choice or operation & Upper bound \\
\midrule
Joint parity reports & $2^{2k}$ per state\\
Ordinary circuit with both signs & $2s$ nodes per report\\
Splits, parity and color change & $(n+1)^{O(1)}$ nodes per literal\\
\bottomrule
\end{tabular}
\end{center}
Each of at most $2k$ masks contributes one bit to the joint report.
For a fixed report, a literal's replacement is shared by all its
uses. The parity test is linear in $n$. The announcement tree of
Lemma~\ref{colors} is polynomial in $n$ and its leaves point to
already built successors or constants. A negative input literal
requires at most one ordinary NOT gate. Combining choices by binary
AND and OR costs at most a constant times the number of branches.
Including default constants, the total size is therefore bounded by
\[
 \underbrace{\cost}_{\text{initial choices}}\,
 \underbrace{\cost}_{\text{states per choice}}\,
 \underbrace{2^{2k}(s+1)(n+1)^{O(1)}}_{\text{new nodes per state}}
 = \cost(s+1).
\]
The calculation adds the cost of each state once. Unfolding every
reference into a fresh copy would invalidate it.

\medskip
\noindent\field{Uniformity}
Generate all syntactic choices, using OR and AND as in
Section~\ref{separate}. It is unnecessary to test whether a
particular word exists. In Lemma~\ref{colors} validate the slot
counts, marked slot and its polynomial, degrees, old colors at
$P_0$ for unmarked slots, and each claimed difference from $p_i$
at the witness. These checks are per speaker against public data.
Failure implies an empty side. On any transcript that passes, the
announced univariate polynomials for differently colored slots
are distinct by the checked witnesses. Thus the root bound supplies
a response even if no pair of actual words could send that transcript.

The algorithm can list the initial choices and the states in the
order just described. It stores the output gate number of each
completed state. Even searching this table by a linear scan for
each reference costs only another factor $\cost$. Indices and gate
addresses have $O(k+\log(n+s+1))$ bits by the size bound.
All local generation work in the two lemmas is covered by
$2^{O(k)}(n+s+1)^{O(1)}$, as is the product of any fixed number
of such bounds. This gives the claimed deterministic time.
\end{proof}

\newpage
\linespread{1.10}\selectfont
\section{Comparison and verification}\label{scope}

\noindent\field{The same input guarantee}
Ren~\cite[Theorem 1]{Ren} also starts with an arbitrary Boolean
circuit and a budget. In both constructions a single circuit works
for every placement of the stars. Both use binary AND and OR,
unary NOT, constants and unrestricted fan-out. For $1\le k\le n$
the relevant upper bounds are
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{12pt}
\begin{tabular}{@{}lll@{}}
\toprule
Construction & Circuit size & Deterministic time \\
\midrule
Ren~\cite{Ren} & $2^{O(k\log(k+2))}P$ & $2^{O(k\log(k+2))}P$\\
Theorem~\ref{main} & $\cost(s+1)$ & $2^{O(k)}P$\\
\bottomrule
\end{tabular}
\end{center}
Here $P$ denotes a possibly different fixed polynomial in $n+s+2$
in each entry. Counting input records as nodes adds at most $n$
for shared inputs. Ren's finer gate estimate is also linear in $s$
for fixed $n,k$~\cite[Section 5, (8)]{Ren}. The comparison concerns
the parameter factor.

\medskip
\noindent\field{Where the costs differ}
Ren uses parity tests on cuts of a block containing at most one
star. Tests for the same address bit and side of a cut share an
output. With $d=1+\lfloor\log n\rfloor$, the extension of a block
uses $R=8d+1$ copies of the circuit for the remaining work.
Two sequences of $k$ cuts refine a partition without merging any
parts. With $B=1+(2k+1)d$ choices per step, the count in
\cite[Sections 4--5]{Ren} contains $B^{2k}R^{2k+1}$. Absorbing the
powers of $\log n$ into a fixed polynomial leaves the stated
$2^{O(k\log(k+2))}$ factor. Indeed, put $q=4k+1$ and
$x=1+\ln n$. The powers of $d$ cost at most $O(1)^q x^q$,
and $x^q\le en(q/e)^q$ by maximizing $x^q e^{-x}$. Here a branch can instead refer to
an existing separator once the permissions and counters agree.
The state count in Section~\ref{count} pays for all these references
without multiplying a continuation cost at every restart.

\medskip
\noindent\field{Logarithmically many stars}
For $s=n^{O(1)}$, Ren's bound gives polynomial size and time when
$k\log(k+2)=O(\log n)$. Section~6 of~\cite[p.~8]{Ren} asks whether
$2^{O(k)}$ suffices. For example, take $k=\lceil\log n\rceil$.
The two parameter estimates then give respectively
\[
 2^{O(\log n\,\log\log n)}=n^{O(\log\log n)}
 \qquad\text{and}\qquad 2^{O(\log n)}=n^{O(1)}.
\]
Theorem~\ref{main} thus guarantees polynomial cost throughout
$k=O(\log n)$. If the source family is polynomial-time uniform
and its budget is polynomial-time computable, the compiled family
is polynomial-time uniform as well. These are upper
bounds. They give no lower bound on Ren's construction. His
antichain argument concerns a monotone decoder given only the test
replies of his Lemma~3, with unspecified replies adversarial. Our circuit is free to use the original input literals.

\newpage

\noindent\field{Other models}
Theorem 34 of \cite{IKS} bounds formula size using a factor
$4^k(\sum_{i=0}^k\binom ni)^2$. Unfolding our shared states
into a formula can duplicate them many times. Our estimates concern
circuits. Formula complexity \cite{LS} and the cost of querying
uncertain inputs \cite{BKS} use different resources. The accompanying
prior-work notes compare the exact claims and record the search limits.

\medskip
\noindent\field{Formal verification}
The declaration \texttt{Hazard.journal\_question} answers the
question as printed in Section~7 of \cite{IK}. One function
$\phi$ works for all $n,k$ and all $n$-input Boolean functions $f$.
The bound is $\phi(k)(L(f)+n+3)(n+1)^2$, where $L(f)$ counts
ordinary gates. For Theorem~\ref{lean}, \texttt{Hazard.compile}
uses $2s+1$ and half the displayed $C(k)$.
For Theorem~\ref{main}, \texttt{Hazard.Machine.construction}
gives a program on a pointer machine. The theorem
\texttt{Hazard.Machine.Binary.circuit\_compiler} gives a fixed
finite controller operating on individual bits. Both prove the
size and time estimates. Appendices~\ref{machine} and~\ref{bits}
describe the checked construction and its cost.

\medskip
\noindent\field{Finite checks}
The Python checks use truth tables through three variables
and a sample on four variables. They test an explicit coloring
of all positions, then test the polynomial recoloring step separately.
Twelve small runs also test the bit simulation
against direct tree evaluation. The README gives reproduction
instructions. These checks do not
establish the asymptotic bounds. This research draft has not been peer reviewed.

\medskip
\noindent\field{Methodology and AI assistance}
William Bergamo directed the research, refined the prompts, redirected
stalled work and requested a wider search for prior results. OpenAI
Astra (\texttt{gpt-6.3-astra} in Codex) developed the arguments,
searched the literature, drafted the paper and wrote the Lean and
Python files. Bergamo also requested a bit-level proof covering
the complete input and output.

\newpage
\appendix
\linespread{1.15}\selectfont
\section{The construction checked in Lean}\label{machine}

The formal proof of Theorem~\ref{main} uses a variant of the
construction. Its starting point is a list of $s$ instructions.
The first instruction is the output. Each instruction is a constant,
an input, a negation or a binary AND or OR. Gate references index
the remaining suffix of the list. Evaluation proceeds from the end,
so any number of gates can reuse a previous result. This convention
counts every record, even an unused one. A topological ordering gives
one record per node of a circuit.

\medskip
\noindent\field{The statement}
There are a finite deterministic program and absolute integers $c,d$
such that for every $1\le k\le n$ and every valid nonempty source list,
the program returns a valid nonempty list of length $S$ with
\[
  S\le 2^{dk}(n+1)^d(s+1),\qquad
  T\le 2^{ck}(n+s+1)^c.
\]
The only inputs are $n$, $k$ and the list. On every Boolean word the
two outputs agree. For each partial word with at most $k$ stars
and each bit $v$, the new output is $v$ if and only if every Boolean
completion makes the original output $v$. In particular, if the
completions disagree then the new output is a star.

\medskip
\noindent\field{Choices of parameters}
Write $\ell(t)=1+\lfloor\log(t+1)\rfloor$. The formal construction
takes $b=\ell(\ell(n))$ and uses $b+1$ for the field and degree
bounds. It reserves one public slot for the marked position and
$b$ private slots for each party. A private entry may be empty.
Each party sends a padded parity report of $2k$ bits, giving at
most $2^{4k}$ pairs. These choices leave the asymptotic bounds
unchanged. The program generates the hash tables, field arithmetic
and greedy color maps from the input. It also handles transcripts
that arise from no pair of words.

\medskip
\noindent\field{Accounting for time}
The machine stores immutable pairs of addresses, with address zero
reserved for the empty value. Reading a field or allocating a pair
costs constant time. The instruction set includes composition,
a test for emptiness and a fold along a list. A fold pays for each
cell and for every execution of its body. The proof in
\texttt{HeapTime.lean} relates the functional semantics to this
address machine and bounds heap growth by the clock.

The bound on $T$ includes building the input heap and traversing
the entire output. Unary gate references give an input representation
of size $O((n+s+1)^2)$ and an output of size $O(S(n+S+1))$.
The remaining issue is the cost of following a pointer. With only
bit operations available, locating a record may require a scan.
Appendix~\ref{bits} gives a simulation with the same form of time
bound, allowing a different absolute exponent.

\newpage
\section{From pointers to individual bits}\label{bits}

How can the compiler follow an address without a random-access
instruction? It keeps the records in order, moves earlier records
to a temporary stack and restores them after the read. Even a full
scan is affordable because the pointer clock bounds the number of
records and every address in them.

\medskip
\noindent\field{The machine}
One finite control state and the top symbols of eight stacks index
a transition table. Each symbol is 0, 1 or empty. In one tick
the table changes the control state and, independently for each
stack, does nothing, pops one bit or pushes one specified bit.
Popping an empty stack leaves it empty. The halt state is absorbing.
Initially only the input stack is occupied. At halt the input is
empty and the entire result is on the output stack.

The six work stacks hold data, saved values, fold frames, heap
records, the reversed part of a scan and temporary bits. Programs
use sequencing, a branch and a loop with a top-symbol test.
Each control dispatch costs a tick. To see why the control is
finite, label each command occurrence with the commands still to
run on exit. A sequence enters its first child with the second
pending. A branch enters one child with the same continuation.
A loop enters its body with the loop itself pending or passes to
its continuation. The body returns to the same loop label on every
iteration. Thus a fixed program needs only finitely many labels.
The formal construction restricts the table to these labels and
proves agreement with the command semantics at every tick.

\medskip
\noindent\field{Reading a circuit}
Write $0_C$ for the empty cell and $[a,b]$ for a pair. Encode a list
as successive pairs of head and tail ending in $0_C$. The numeral
$\bar j$ is a list of $j$ empty cells. Bits as cells are $\bar 0$
and $\bar 1$. Each record has the form $[\bar a,[\bar b,P]]$.
The two tags and the payload $P$ are as follows.
\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Record & $ab$ & Payload \\
\midrule
Constant $v$ & 00 & $\bar v$\\
Input $j$ & 01 & $\bar j$\\
Negation of gate $r$ & 10 & $\bar r$\\
Binary gate on $r,s$ & 11 & $[\bar v,[\bar r,\bar s]]$, with $v=1$ for OR, $v=0$ for AND\\
\bottomrule
\end{tabular}
\end{center}
Indices start at zero. Gate references count from the start of
the remaining suffix.

Let $L$ be the resulting list of records. The input tree is
$[\bar n,[\bar k,L]]$. The output encodes the new record list alone. To serialize a tree, write 0 for $0_C$ and write
$\sigma(a)\sigma(b)1$ for $[a,b]$, where $\sigma$ is this same
serialization. The reader pushes address zero for each 0. For a 1
it pops the right and left addresses, allocates their pair and
pushes its address. For example, $00011$ constructs
$[0_C,[0_C,0_C]]$. The final bit and a recursive parse from the
right determine a unique last tree. The number of bits is exactly
the number of cell occurrences, including empty cells.

\newpage
\noindent\field{Heap operations}
Internally, address $j$ occupies $1^j0$ with its first bit at
the top. Moving it means first placing a 0 on the destination,
then transferring one 1 at a time and consuming the source
delimiter. To copy it, also write a temporary copy and move that
copy back. No instruction duplicates an unbounded word.

The oldest pair is at the top of the heap stack, left field first.
To read address $j+1$, remove the first 1 of its address and use
the remaining $j$ ones to skip $j$ pairs. Move each field onto
the undo stack. At the selected pair, also copy both fields to the
data stack. Reversing the moves restores the heap, including the
selected pair. Address zero has two zero projections. To allocate,
move all pairs aside, counting from one, put the new pair at the
bottom and restore the old pairs. The count is the new address.

\medskip
\noindent\field{Calls and folds}
Each pointer instruction replaces the argument at the top of the data stack by
its result. It preserves any older data and saved frames. A binary
constructor saves its argument, evaluates the left child, restores
the argument, evaluates the right child and allocates the pair.
A test saves the argument while evaluating the condition, inspects
the result's first bit and runs just the selected branch.

A fold puts a 0 marker on the frame stack. It follows the right
spine of the list and saves each left address with a leading 1,
even when the address is zero. It then removes the heads in reverse
order. For each head $x$ and current accumulator $a$, two allocations
give the body its argument $[e,[x,a]]$, with $e$ the saved environment.
The first 0 marker ends this fold. A nested fold uses a fresh marker.
Induction on the spine gives exactly the pointer interpreter's heap
and result. Output traversal opens each pair and visits the right
child before the left. Pushing the tag at each visit produces
$\sigma$ in forward order, including repeated uses of a shared cell.

\medskip
\noindent\field{Cost}
Take $T$ as in Appendix~\ref{machine}, including input and output.
The heap has at most $T$ records, each field at most $T+1$ bits.
A field transfer uses at most $2T+5$ ticks, two per 1 for the
loop test and move, plus five for the delimiter, exit test and
sequencing. Skipping or restoring
one pair, with loop control, fits in $4T+16$. Put
$D=(T+1)(4T+16)$. A read or allocation costs at most $10D$,
including both scans. The extra $4T+16$ in $D$ leaves room
for a pair even on an empty heap.

For example, the downward step of a fold opens a pair, swaps its
fields on the data stack and saves the head with its marker. It
costs at most $30D$. On the way up, restoring the head and building
the two argument pairs costs at most $80D$ in addition to the body.
The proof allows $200D$ per pointer-clock unit, including control
and temporary copies. Each body execution is charged separately.
Two final loop tests and two sequence dispatches add four ticks.
The resulting bound is
\[
  200T(T+1)(4T+16)+4=O((T+1)^3).
\]
Substituting the bound on $T$ gives $2^{O(k)}(n+s+1)^{O(1)}$.
The theorem \texttt{circuit\_compiler} in \texttt{StackTable.lean}
fixes the finite machine and both exponents before $n,k$ and the
source circuit. The time bound is external to the machine.
\end{document}